\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Maximal independent sets in triangle-free graphs at the quarter-degree threshold},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\mis}{mis}
\newcommand{\reps}{\mathcal{X}}

\title{Maximal independent sets in triangle-free graphs\\
       at the quarter-degree threshold}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For all sufficiently large integers \(s\), the maximum number of maximal
independent sets in a triangle-free graph on \(4s\) vertices with minimum
degree at least \(s+1\) is \(4\cdot 2^s+s^2-5s-4\). The unique extremal
graph is obtained from two copies of \(K_{s,s}\) by deleting a perfect
matching in each and joining corresponding deleted pairs by all four
possible edges. Every other graph under the same hypotheses has at most
\(3.99\cdot 2^s\) maximal independent sets. We show that the endpoint
sets of induced matchings with at least \(s-s^{2/3}\) edges fall into at
most four classes. A single induced subgraph for each class suffices to
count all but \(o(2^s)\) of the maximal independent sets. Two induced
matchings of size \(s\) with distinct, intersecting endpoint sets
force the graph to be extremal.
\end{abstract}

\section{Introduction}

An independent set in a graph \(G\) is \emph{maximal} if every vertex
outside the set has a neighbor in it. Write \(\mis(G)\) for the number
of maximal independent sets in \(G\). All graphs are finite, simple and
undirected. We count the empty set in the graph of order zero.

Hujter and Tuza~\cite{HT} proved that a triangle-free graph on \(n\)
vertices has at most \(2^{n/2}\) maximal independent sets. For even \(n\)
a perfect matching attains this bound. A large degree at every vertex
can change the exponential rate. For a \(d\)-regular triangle-free graph
\(G\) on \(n\) vertices, Ilinca and Kahn~\cite[Theorem~1.2(a)]{IK}%
\footnote{Theorem and section numbers in citations refer to the
arXiv versions linked in the bibliography.} proved that
\[
  \log_2\mis(G)\le (1+o(1))\frac{n}{4}
  \qquad\text{as }d\to\infty.
\]
At \(n=4s\) and \(d\ge s+1\) this gives \(2^{s+o(s)}\) as an upper
bound. We determine the exact maximum in this range even when the
degrees vary and only the minimum degree is prescribed.

For comparison, in the class of all graphs, Xiao, Wang and
Tu~\cite{XWT} studied the extremal problem with a minimum degree
condition. Gao, Zhang and Zhao~\cite{GZZ} determined the maximum and
the extremal graphs for each fixed minimum degree lower bound
\(k\ge 3\) and all sufficiently large orders. Here the lower bound
grows linearly with the order, and triangle-freeness controls how the
neighborhoods of adjacent vertices can meet an induced matching.

To define \(Q_s\), take two copies of \(K_{s,s}\), with sides \(A,D\)
in the first copy and \(B,C\) in the second. Label the vertices in
each side by \([s]=\{1,\ldots,s\}\), using lower-case letters for the
vertices. Delete the edges \(a_id_i\) and \(b_ic_i\) for each \(i\).
Between the copies add all four edges joining \(\{a_i,d_i\}\) to
\(\{b_i,c_i\}\) for each \(i\), and no others.

\begin{theorem}\label{thm:main}
For every sufficiently large integer \(s\), every triangle-free graph
\(G\) on \(4s\) vertices with \(\delta(G)\ge s+1\) satisfies
\[
  \mis(G)\le 4\cdot 2^s+s^2-5s-4.
\]
Equality holds if and only if \(G\cong Q_s\). Moreover, if
\(G\not\cong Q_s\), then \(\mis(G)\le 3.99\cdot 2^s\).
\end{theorem}

The factor four has a simple interpretation in \(Q_s\). Choose one
side in each copy. Their union induces a matching of size \(s\), and
all but \(2s+2\) of the \(2^s\) ways to choose one vertex from each edge
use at least two vertices from each side when \(s\ge 3\). Each such
choice gives a maximal independent set and determines the two sides
uniquely. There are four choices of the sides.

To explain why four is an upper bound for the leading factor, we study
\emph{induced matchings}, that is, matchings whose endpoints induce
exactly the matching edges. We call the endpoint set of such a matching
its \emph{support}. Under the hypotheses of Theorem~\ref{thm:main},
an induced matching has at most \(s\) edges. In
Section~\ref{sec:supports} we show that supports of matchings with at
least \(s-s^{2/3}\) edges fall into at most four classes under the
relation of sharing an edge.

The counting step uses a maximum-degree deletion procedure. The number
of possible deletion records is subexponential in \(s\), which still
leaves a factor too large to recover the leading constant. We use the
records to discard a family of \(o(2^s)\) maximal independent sets.
For the remaining sets, a large induced matching survives deletion.
Its class alone specifies a vertex set containing the \emph{entire}
original maximal independent set. Counting once in each of these at
most four vertex sets gives a constant loss for every class with no
matching of size \(s\). Finally, two distinct intersecting supports of
matchings of size \(s\) force \(G\cong Q_s\).

\section{Counting in the extremal graph}

\begin{proposition}\label{prop:count}
For \(s\ge 3\), the graph \(Q_s\) is triangle-free and
\((s+1)\)-regular, and
\[
  \mis(Q_s)=4\cdot 2^s+s^2-5s-4.
\]
\end{proposition}

\begin{proof}
Every vertex has \(s-1\) neighbors in its own copy and two in the
other copy. Each copy is bipartite, and the two neighbors across the
copies form a deleted pair. This rules out every triangle.

Let \(I\) be a maximal independent set. The indices used by \(I\) in
the two copies are disjoint. Call a copy \emph{mixed} if \(I\) meets
both its sides. In a mixed copy, vertices on opposite sides can belong
to \(I\) together only at the same index. Thus \(I\) meets that copy
in exactly one deleted pair, which dominates the rest of the copy.

\smallskip
\noindent\emph{Both copies are mixed.}
Any two distinct indices, one for each copy, give a maximal independent
set. This accounts for \(s(s-1)\) sets.

\smallskip
\noindent\emph{Exactly one copy is mixed.}
If the deleted pair has index \(i\), it cannot dominate any vertex of
the other copy at a different index. Hence \(I\) meets one side of the
other copy. Every vertex of that side except the one at \(i\) must
belong to \(I\), since any omitted one at a different index could be
added. These \(s-1\ge 2\) vertices dominate the opposite side, and the
mixed pair dominates both vertices at \(i\) in the other copy. Choosing
the mixed copy, the index and the other side gives \(4s\) sets.

\smallskip
\noindent\emph{Neither copy is mixed.}
If \(I\) misses a copy, domination of that copy requires all indices
on one side of the other copy. Each of the four entire sides works.
Otherwise \(I\) chooses one side in each copy. The two sets of indices
partition \([s]\), since an unused index would allow a vertex to be
added on either chosen side. If one part were a singleton, the other
vertex of its deleted pair could be added. Conversely, if each part
has size at least two, each unchosen side is dominated within its
copy, and each omitted vertex on a chosen side is dominated from the
other copy. For each of the four choices of sides, the first part can
be any subset of \([s]\) except those of size \(0,1,s-1\) or \(s\).

Summing gives
\begin{align*}
  \mis(Q_s)&=s(s-1)+4s+4+4(2^s-2-2s)\\
           &=4\cdot 2^s+s^2-5s-4. \qedhere
\end{align*}
\end{proof}

\section{A bound in terms of the induced matching number}

Write \(\nu(H)\) for the largest number of edges in an induced matching
of \(H\). Kahn and Park~\cite[Theorem~1.4]{KPstability} showed that a
triangle-free graph on \(n\) vertices with \(2^{n/2-o(n)}\) maximal
independent sets has an induced matching covering all but \(o(n)\)
vertices. Palmer and Patk\'os~\cite[Theorem~6]{PP} proved the explicit
bound \(\mis(H)\le 2^m c^{n-2m}\) for triangle-free \(H\) of order \(n\)
with \(\nu(H)\le m\), where \(c=1.40759\ldots\) is the largest real root
of \(x^6-2x^2-2x-1=0\). The induction below reduces this base to \(7/5\).
We use the resulting estimate both to discard small contributions and
to obtain a fixed loss when a matching falls short by just one edge.

For a vertex \(v\), let \(N_H(v)\) denote its open neighborhood and
\(N_H[v]=N_H(v)\cup\{v\}\). Deleting vertices always leaves the induced
subgraph on the remaining vertices.

\begin{lemma}\label{lem:penalty}
Let \(H\) be a triangle-free graph of order \(n\) with \(\nu(H)=m\).
For \(b=7/5\) we have
\[
  \mis(H)\le 2^m b^{n-2m}
          =2^{n/2}\left(\frac{49}{50}\right)^{n/2-m}.
\]
\end{lemma}

\begin{proof}
Put \(f(n,m)=b^n(2/b^2)^m\), which is increasing in \(m\). We induct
on \(n\). The counts for the empty graph, a single vertex and a single
edge are \(1,1,2\), respectively. Maximality holds separately in each
component, so the counts multiply over components. The induced matching
numbers add, and \(f\) is multiplicative under addition of its argument
pairs. Induction therefore handles disconnected graphs.

Suppose that \(H\) is connected and \(n\ge 3\). For any vertex \(v\),
\begin{equation}\label{eq:split}
  \mis(H)\le \mis(H-v)+\mis(H-N_H[v]).
\end{equation}
A maximal independent set omitting \(v\) remains maximal in \(H-v\).
From one containing \(v\), removing \(v\) gives a maximal independent
set in \(H-N_H[v]\), since \(v\) dominates no vertex there. Both maps
are injective on their respective families. Any induced subgraph
obtained by deleting \(j>0\) vertices has induced matching number at
most \(m\), so its count is at most \(b^{-j}f(n,m)\) by induction.
If \(v\) has degree at least three, \eqref{eq:split} now suffices since
\[
  b^{-1}+b^{-4}=\frac{2340}{2401}<1.
\]

It remains to consider paths and cycles. On a path let \(u\) be an
end and \(w\) its neighbor. A maximal independent set contains exactly
one of \(u,w\), since it must dominate \(u\). Deleting the closed
neighborhood of the chosen vertex removes two or three vertices,
respectively, giving the factor \(b^{-2}+b^{-3}<1\).

On a cycle of length at least four, \(H-v\) in \eqref{eq:split} is
a path on at least three vertices. Splitting this path at an end as
above removes a total of three or four vertices of \(H\). The second
term of \eqref{eq:split} removes three. The resulting factor is
\(2b^{-3}+b^{-4}=2375/2401<1\). Triangle-freeness excludes the
remaining cycle length.
\end{proof}

\section{Intersections of large supports}\label{sec:supports}

Fix a triangle-free graph \(G\) on \(4s\) vertices with
\(\delta(G)\ge s+1\). Write \(V=V(G)\), \(N(v)=N_G(v)\) and
\(\deg_U(v)=|N(v)\cap U|\) for \(U\subseteq V\). Recall that a support
\(X\) is a set for which \(G[X]\) is a disjoint union of edges.
Put \(m_X=|X|/2\).

\begin{lemma}\label{lem:cut}
Every support \(X\) satisfies \(m_X\le s\). Writing \(m=m_X\), we have
\begin{equation}\label{eq:cut}
  \sum_{v\in V\setminus X}\bigl(m-\deg_X(v)\bigr)\le 2m(s-m),
\end{equation}
and each summand is nonnegative. If \(m=s\), every vertex outside
\(X\) is adjacent to exactly one endpoint of every edge of \(G[X]\),
and every vertex of \(X\) has degree \(s+1\) in \(G\).
\end{lemma}

\begin{proof}
Each vertex in \(X\) has at least \(s\) neighbors outside \(X\).
Triangle-freeness allows an outside vertex at most one neighbor on
each edge of \(G[X]\). Hence
\[
  2ms\le \sum_{v\in V\setminus X}\deg_X(v)\le m(4s-2m).
\]
This gives \(m\le s\) for \(m>0\), and the difference between the two
outer terms gives \eqref{eq:cut}. For \(m=s\) both inequalities are
equalities, forcing equality in each vertex bound.
\end{proof}

Put \(t=s^{2/3}\). A support \(X\) is \emph{large} if \(m_X\ge s-t\).
For the estimates involving \(t\) we assume \(s\ge 1000t\), which holds
for all sufficiently large \(s\).

\begin{lemma}\label{lem:classes}
Two large supports \(X,Y\) share an edge if and only if
\(\lvert X\triangle Y\rvert\le 4t\). In this case
\(\lvert X\cup Y\rvert\le 2s\). Sharing an edge is an equivalence
relation on large supports, with at most four classes.
\end{lemma}

\begin{proof}
For any two large supports write
\[
  A=X\cap Y,\quad B=X\setminus Y,\quad C=Y\setminus X,\quad
  D=V\setminus(X\cup Y).
\]
If \(A\) contains an edge, its endpoints are paired in both matchings.
All their other neighbors lie in \(D\). The two sets of such neighbors
are disjoint and each has size at least \(s\). Thus \(|D|\ge 2s\),
so \(|X\cup Y|\le 2s\) and
\[
  |X\triangle Y|=2|X\cup Y|-|X|-|Y|\le 4t.
\]
If \(A\) is independent, it contains at most one endpoint of each edge
of \(G[X]\). Hence \(|A|\le s\) and \(|X\triangle Y|\ge 2s-4t\).
The triangle inequality and \(8t<2s-4t\) give transitivity. Reflexivity
and symmetry are immediate.

Choose one representative of each class. If they are pairwise disjoint,
there are at most two, since \(3(2s-2t)>4s\). Otherwise fix two
intersecting representatives \(X,Y\) and use the partition above.
Now \(A\) is nonempty and independent. Each \(a\in A\) has one partner
in \(B\) and one in \(C\), and all its other neighbors lie in \(D\).
In particular \(\deg_D(a)\ge s-1\). Since
\[
  |D|=|A|+2(s-m_X)+2(s-m_Y),
\]
we obtain
\begin{align*}
  s-1-4t &\le |A|\le s,          & s-1 &\le |D|\le s+4t,\\
  s-2t   &\le |B|\le s+1+4t,     & s-2t &\le |C|\le s+1+4t.
\end{align*}

We show that every large support \(Z\) lies almost entirely in the
union of one part from \(\{A,D\}\) and one from \(\{B,C\}\).
If \(a\in Z\cap A\), then \(a\) misses at most \(4t+1\) vertices of
\(D\) and has just one neighbor in \(Z\). Thus, whether or not \(Z\)
meets \(A\),
\[
  \min\{|Z\cap A|,|Z\cap D|\}\le 4t+2.
\]
For the other pair, let \(B_0\) consist of the \(|A|\) partners in
\(B\) of vertices of \(A\). A vertex \(u\in B_0\) cannot be adjacent
to any neighbor in \(D\) of its partner. Hence \(\deg_D(u)\le 4t+1\).
As \(u\) has just one neighbor in \(X\), it has at least \(s-4t-1\)
neighbors in \(C\), missing at most \(8t+2\) vertices there. If \(Z\)
meets \(B_0\), it follows that \(|Z\cap C|\le 8t+3\). Otherwise
\[
  |Z\cap B|\le |B\setminus B_0|=2m_X-2|A|\le 8t+2.
\]
In either case \(\min\{|Z\cap B|,|Z\cap C|\}\le 8t+3\).

From each pair of parts choose the one meeting \(Z\) in more vertices,
breaking ties arbitrarily, and let \(W\) be their union. Then
\[
  |W|\le 2s+10t,\qquad
  |Z\setminus W|\le 12t+5\le 17t,\qquad
  |Z\cap W|\ge 2s-19t.
\]
If two representatives gave the same \(W\), their intersection in
\(W\) would have size at least \(2(2s-19t)-(2s+10t)=2s-48t>s\).
Such an intersection contains an edge, contrary to the choice of
representatives. The four choices for \(W\) therefore suffice.
\end{proof}

\section{Counting once per class}

In each class of large supports choose \(X\) maximizing \(m_X\) within
the class. Let \(\reps\) be the set of these representatives, possibly
empty. Put
\[
  k=\lceil\sqrt{s}\rceil,\qquad h=k+2t,\qquad
  L_X=\{v\in V:\deg_X(v)\le h\}\quad (X\in\reps).
\]
We have \(X\subseteq L_X\) and \(h\le 3t\). The choice of \(h\)
allows us to pass from any support \(Y\) in the class to \(X\).
Indeed, Lemma~\ref{lem:classes} gives
\begin{equation}\label{eq:transfer}
  |X\setminus Y|=|X\cup Y|-|Y|\le 2t,
  \qquad
  \deg_Y(v)\le k\ \Longrightarrow\ v\in L_X.
\end{equation}

\begin{lemma}\label{lem:local}
For every \(X\in\reps\), with \(d=s-m_X\),
\[
  \mis(G[L_X])\le 2^s\left(\frac{99}{100}\right)^d.
\]
\end{lemma}

\begin{proof}
Write \(m=m_X\). Each vertex of \(L_X\setminus X\) contributes at least
\(m-h>0\) to the sum in \eqref{eq:cut}. Thus
\begin{equation}\label{eq:extra}
  |L_X\setminus X|
  \le \frac{2md}{m-h}
  =2d\left(1+\frac{h}{m-h}\right)
  \le \left(2+\frac{1}{100}\right)d,
\end{equation}
where we used \(h/(m-h)\le 3t/(s-4t)\le 3/996<1/200\).

We claim that \(\nu(G[L_X])=m\). The support \(X\) gives the lower
bound. If \(G[L_X]\) contained a larger induced matching, its support
\(Y\) would be large in \(G\). Since \(d\le t\), \eqref{eq:extra} gives
\[
  |X\cap Y|\ge |Y|-|L_X\setminus X|
    \ge 2s-2t-\left(2+\frac{1}{100}\right)t>s.
\]
Hence \(X\cap Y\) contains an edge of \(G[X]\), contradicting the
choice of \(X\) as a largest support in its class.

Now Lemma~\ref{lem:penalty} and \eqref{eq:extra} yield
\[
  \mis(G[L_X])
  \le 2^{s-d}b^{(2+1/100)d}
  =2^s\left(\frac{49}{50}b^{1/100}\right)^d,
  \qquad b=\frac75.
\]
By concavity, \(b^{1/100}\le 1+(b-1)/100=1.004\), so the base in
parentheses is less than \(99/100\).
\end{proof}

We next show that all but \(o(2^s)\) maximal independent sets are
contained in some \(L_X\). We use the deletion procedure of Kahn and
Park~\cite[Section~3.1]{KPstability}, stopping when the maximum degree
is at most \(k\). See also their formulation with a variable stopping
rule~\cite[Section~3]{KPcube}.

\begin{lemma}\label{lem:cover}
Uniformly over all graphs \(G\) under consideration,
\begin{equation}\label{eq:cover}
  \mis(G)\le \sum_{X\in\reps}\mis(G[L_X])+o(2^s).
\end{equation}
\end{lemma}

\begin{proof}
Fix an order on \(V\). For a maximal independent set \(I\) start
with all vertices present and a record \(F=\varnothing\). While the
current induced graph has maximum degree greater than \(k\), take the
first vertex \(v\) of maximum degree. If \(v\notin I\), delete \(v\).
If \(v\in I\), add \(v\) to \(F\) and delete its closed neighborhood
in the current graph. Let \(R\) be the set of remaining vertices.

Each recorded vertex accounts for at least \(k+2\) deletions. The
record \(F\) determines \(R\), since the procedure can be repeated
using membership in \(F\) for each test. Indeed, each tested vertex is
deleted immediately and is recorded exactly when the test succeeds.
The number of possible records is at most
\[
  P_s=\sum_{j=0}^{\lfloor 4s/(k+2)\rfloor}\binom{4s}{j}
  \le (4s+1)^{1+4s/(k+2)}
  =2^{O(\sqrt{s}\log s)}=2^{o(t)}.
\]
Independence gives \(I=F\cup(I\cap R)\), and there are no edges
between \(F\) and \(R\). Every vertex of \(R\setminus I\) must
therefore have a neighbor in \(I\cap R\). Thus \(I\cap R\) is
maximal in \(G[R]\), and a fixed record accounts for at most
\(\mis(G[R])\) sets.

Suppose first that \(\nu(G[R])<s-t\). If \(G[R]\) has an edge,
each endpoint has at least \(s+1-k\) neighbors outside \(R\). The
two neighborhoods outside \(R\) are disjoint, giving
\[
  |R|\le 4s-2(s+1-k)\le 2s+2k.
\]
With \(b=7/5\) we have \(2/b^2>1\), so Lemma~\ref{lem:penalty} gives
\[
  \mis(G[R])\le b^{2s+2k}(2/b^2)^{s-t}
             =2^{s+k}\left(\frac{49}{50}\right)^{t+k}.
\]
An edgeless \(G[R]\) has just one maximal independent set regardless
of its order. Summing over the records in this case gives at most
\[
  P_s\left(1+2^{s+k}\left(\frac{49}{50}\right)^{t+k}\right)
  =o(2^s),
\]
since \(\log_2 P_s=o(t)\), \(k=o(t)\) and \(t=o(s)\). This bound
depends only on \(s\).

For every remaining record there is a large support \(Y\subseteq R\).
Let \(X\in\reps\) represent its class. Each vertex of \(I\cap R\)
has at most \(k\) neighbors in \(Y\), and each vertex of \(F\) has
none. By \eqref{eq:transfer} we have \(I\subseteq L_X\).
Maximality in \(G\) implies maximality in \(G[L_X]\) for every such
\(I\). Consequently the single count \(\mis(G[L_X])\) covers all
sets assigned to \(X\), regardless of their records. Summing over
\(X\) proves \eqref{eq:cover}.
\end{proof}

\section{Rigidity and the proof of the theorem}

The loss in Lemma~\ref{lem:local} vanishes precisely when \(m_X=s\).
At that size equality holds throughout the cut count in
Lemma~\ref{lem:cut}. Applying the equality conditions to two intersecting
supports determines every adjacency of \(G\).

\begin{lemma}\label{lem:rigidity}
Let \(s\ge 3\). If \(X,Y\) are distinct intersecting supports with
\(m_X=m_Y=s\), then \(G\cong Q_s\).
\end{lemma}

\begin{proof}
Again let \(A=X\cap Y\), \(B=X\setminus Y\), \(C=Y\setminus X\)
and \(D=V\setminus(X\cup Y)\). Now \(|D|=|A|\). If \(A\) contained
an edge, the disjoint neighborhoods of its endpoints outside
\(X\cup Y\) would give \(|D|\ge 2s\), forcing \(X=Y\). Thus \(A\)
is independent and \(1\le |A|\le s\).

Fix \(a\in A\) and denote its partners in \(B,C\) by \(u,w\),
respectively. By Lemma~\ref{lem:cut}, \(a\) has degree \(s+1\)
and hence exactly \(s-1\) neighbors in \(D\). The vertex \(u\)
lies outside \(Y\), so the same lemma gives \(\deg_Y(u)=s\).
It must have a neighbor outside \(Y\). It has none in \(B\), as
it is paired with \(a\) in \(X\). Thus it has a neighbor in \(D\),
and this neighbor cannot be adjacent to \(a\). Together with the
\(s-1\) neighbors of \(a\) this gives \(|D|\ge s\). Consequently
\[
  |A|=|B|=|C|=|D|=s.
\]

Index \(A=\{a_1,\ldots,a_s\}\) and write \(b_i,c_i\) for the partners
of \(a_i\) in \(B,C\). These exhaust \(B,C\), respectively. Let \(d_i\)
be the unique nonneighbor of \(a_i\) in \(D\). The argument for \(u\)
gives \(N(b_i)\cap D=\{d_i\}\), and interchanging \(X,Y\) gives
\(N(c_i)\cap D=\{d_i\}\).

By Lemma~\ref{lem:cut}, \(b_i\) is adjacent to exactly one endpoint
of each edge \(a_jc_j\) in \(Y\). It is adjacent to \(a_j\) precisely
when \(i=j\). Hence \(b_ic_j\) is an edge precisely when \(i\ne j\).
If \(d_i=d_j\) for distinct indices, then \(b_i,c_j,d_i\) form a
triangle. Thus the \(d_i\) are distinct and exhaust \(D\).
For \(i\ne j\) choose \(\ell\notin\{i,j\}\). The vertices \(d_i,d_j\)
share the neighbor \(a_\ell\), so \(D\) is independent. The matching
descriptions already give independence of \(A,B,C\).

It follows that \(A,D\) and \(B,C\) form the two copies of \(K_{s,s}\)
with their diagonal matchings deleted. The edges between the copies
are precisely the four edges from \(\{a_i,d_i\}\) to \(\{b_i,c_i\}\)
for each \(i\). This is \(Q_s\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume \(G\not\cong Q_s\). By Lemma~\ref{lem:rigidity} the
representatives with \(m_X=s\) are pairwise disjoint. Each has \(2s\)
vertices, so their number \(r\) is at most two. There are at most four
representatives in all by Lemma~\ref{lem:classes}. Applying
Lemmas~\ref{lem:local} and~\ref{lem:cover}, we obtain
\begin{align*}
  \mis(G)
    &\le \left(r+(4-r)\frac{99}{100}+o(1)\right)2^s\\
    &\le (3.98+o(1))2^s.
\end{align*}
The error is uniform, so this is at most \(3.99\cdot 2^s\) for all
sufficiently large \(s\). For such \(s\) this bound is strictly below
\(4\cdot 2^s+s^2-5s-4\). Proposition~\ref{prop:count} gives the claimed
value for \(Q_s\) and verifies that it satisfies the hypotheses.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}